\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{tikz}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Dimension spectra of multilinear representations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Universal Dimension Spectra and Undecidable Periods of Multilinear Matroid Representations},
  pdfkeywords={multilinear matroids, dimension spectra, rank defect, undecidability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb Z_{>0}}
\DeclareMathOperator{\rk}{rk}
\newcommand{\Spec}{\mathcal S}

\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Universal Dimension Spectra and Undecidable Periods\\
of Multilinear Matroid Representations}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For a finite matroid, which positive integers $m$ admit a representation by $m$-dimensional subspaces with every subset rank multiplied by $m$? We realize every additive set by a single simple rank-three matroid simultaneously over all infinite fields. For a nonempty set the construction singles out one three-point line. At every excluded dimension all ranks can be attained exactly except on that same triple, where the excess is one. A spectrum generated by $d_1,\ldots,d_s$ requires only $O(\sum_i d_i)$ elements in this construction. Over any fixed infinite field, the eventual period cannot be computed even when the minimum feasible dimension is two and relaxing the distinguished line gives a scalar representation. More generally, for a prescribed nonempty finite initial segment of the spectrum we characterize which lists of candidate periods allow an algorithm over computable infinite fields or algebraically closed fields.
\end{abstract}
\noindent\textbf{Keywords:} multilinear representation, matroid, dimension spectrum, rank defect, finite quotient.

\noindent\textbf{2020 Mathematics Subject Classification:} 05B35, 20F10, 03D35.

\section{Which dimensions are possible?}\label{sec:intro}
A two-dimensional representation of a matroid gives representations in every even dimension by direct sums. Does the matroid also have a representation in an odd dimension? One odd witness would guarantee every sufficiently large dimension. We show that no algorithm answers this question, even for rank three and even if changing the rank of just one triple makes dimension one feasible.

We approach the question from the opposite direction first. Given the desired dimensions, we construct a matroid that has exactly those dimensions. The construction also identifies a single subset on which to place all the error when the dimension is excluded.

\subsection{Exact dimensions and rank excess}
Let $M$ be a finite simple rank-three matroid on $E$, with rank function $r$. For a field $K$ and $m\in\N$, assign to each $e\in E$ an $m$-dimensional subspace $U_e\subset K^{3m}$. Write
\[
 r_U(X)=\dim_K\sum_{e\in X}U_e,\qquad
 \Spec_K(M)=\{m\in\N:\exists U\ \ \forall X\subseteq E,\ r_U(X)=m r(X)\}.
\]
Such an exact assignment is a multilinear representation of dimension $m$, also called an $m$-arrangement. We use the word \emph{dimension} for the common dimension of the individual subspaces. For infinite $K$ define the optimal absolute rank excess by
\begin{equation}\label{eq:excess}
 A_m^K(M)=\min_{U:\, r_U\ge m r}\ \max_{X\subseteq E}\bigl(r_U(X)-m r(X)\bigr).
\end{equation}
The inequalities are pointwise. They force every basis to span $K^{3m}$. The minimum exists because the values are integers and the feasible set is nonempty. Indeed, choose distinct $t_e\in K$ and take $m$ copies of the scalar columns $(1,t_e,t_e^2)^{\mathsf T}$. Their subset ranks are $m\min(3,|X|)$. In particular $A_m^K=0$ exactly on the spectrum. Whenever we prove an optimum of one, the same value holds if one minimizes the maximum absolute discrepancy without the lower bounds, by integrality.

\begin{theorem}[Realization over every infinite field]\label{thm:all}
A subset $S\subseteq\N$ occurs as $\Spec_K(M)$ simultaneously over every infinite field $K$ for one simple rank-three matroid $M$ if and only if $S$ is closed under addition. For a nonempty $S=\langle d_1,\ldots,d_s\rangle_{>0}$, the set of positive sums with repetitions allowed, one can construct $M$ effectively on $O(\sum_i d_i)$ elements so that
\begin{equation}\label{eq:binary}
 \Spec_K(M)=S,\qquad A_m^K(M)=\mathbf 1_{\{m\notin S\}}
       \quad (m\ge1)
\end{equation}
for every infinite field. Moreover $M$ has a distinguished three-point line $H$ such that for each $K$ and $m$ as above there is an assignment with
\begin{equation}\label{eq:one}
       r_U(X)=m r(X)+\mathbf 1_{\{m\notin S\}}\mathbf 1_{\{X=H\}}
           \qquad(X\subseteq E).
\end{equation}
For the empty spectrum only the exact realization assertion is made.
\end{theorem}

For example, the positive sums of $3$ and $5$ miss just $1,2,4,7$. At these four dimensions the same triple can have rank $3,5,9,15$, respectively, in place of $2,4,8,14$. Even a proper superset of that triple has its exact target rank. The location is fixed by the construction. We make no uniqueness claim about optimal assignments.

In a simple rank-three matroid a three-point line is a circuit-hyperplane. Its \emph{relaxation} declares the triple to be a basis, changing only its rank from two to three. Equivalently, remove the triple from the list of nontrivial lines and retain its pairs as two-point lines. The basis argument in Theorem~\ref{thm:group67} verifies this description. If $S$ is nonempty and $1\notin S$, equation~\eqref{eq:one} at $m=1$ gives a scalar representation of the relaxation over every infinite field.

\begin{lemma}[Arithmetic of spectra]\label{lem:arith}
Every nonempty additive $S\subseteq\N$ is finitely generated. If $g=\gcd S$, membership eventually coincides with divisibility by $g$. Hence $g$ is the least eventual period of its indicator.
\end{lemma}
\begin{proof}
Divide by $g$ and let $a$ be the least member of the resulting set. Its residues modulo $a$ form a subgroup, since every nonempty additive subset of a finite group contains zero and the inverses of its members. The gcd is now one, so every residue occurs. The least positive representatives in the set, including $a$ for residue zero, generate it by addition of copies of $a$. Every integer at least their maximum belongs. After scaling back, any eventual period must preserve sufficiently large multiples of $g$ and hence be divisible by $g$.
\end{proof}

Direct sums of representations prove additivity of $\Spec_K(M)$. For a nonempty spectrum write $g_K(M)=\gcd\Spec_K(M)$. The conductor of a cofinite spectrum is the least positive $c$ such that every integer at least $c$ belongs to it.

\begin{theorem}[Period with a known minimum]\label{thm:decision}
Fix any infinite field $K$. Given the rank table of a simple rank-three matroid with $\min\Spec_K(M)=2$, no algorithm decides whether $g_K(M)=1$ or $2$. One may also specify a three-point line whose relaxation is scalar representable over $K$. Over a computable infinite field the dimension-two witness and the scalar representation of the relaxation may both be supplied. Even on the cofinite instances in this family, the conductor admits no total computable upper bound in $|E|$.
\end{theorem}

Section~\ref{sec:decision} proves Theorem~\ref{thm:decision}. The promise already forces the binary formula for the optimal excess. At any odd $m$, take $(m-1)/2$ copies of a dimension-two witness and one scalar Vandermonde assignment as above. In a simple rank-three matroid the latter can raise a rank by at most one. Thus the same decision problem asks whether the excess sequence eventually vanishes or alternates forever. In either case the normalized error $A_m^K/m$ tends to zero. The table lists all possibilities, since adding two to a feasible dimension gives another feasible dimension.
\begin{center}
\small
\begin{tabular}{@{}llcc@{}}
\toprule
Odd dimensions & Exact spectrum & Period & Last gap\\
\midrule
None & $2\N$ & $2$ & No last gap\\
Least odd dimension $h\ge3$ & $\langle 2,h\rangle_{>0}$ & $1$ & $h-2$\\
\bottomrule
\end{tabular}
\end{center}

Throughout, the period means the least positive eventual period. The decision problem takes a finite integer rank table as input and uses no oracle for $K$. A computable field here has an effective enumeration, decidable equality and computable field operations. We prove a more general decision criterion in Theorem~\ref{thm:prefix}. Section~\ref{sec:transfer} gives the geometric construction. Sections~\ref{sec:all} and~\ref{sec:char} treat the inverse problem and exceptional characteristics.

\subsection{Relation to earlier work}\label{sec:prior}
For background on multilinear matroids see Pendavingh and van Zwam~\cite{pvz61}. K\"uhne and Yashfe~\cite{kuhneyashfe36} proved undecidability of the existence of a representation in \emph{some} dimension. Their reduction uses a finite family of matroids and permits a change of dimension. Group representations and approximate equations also enter their generalized Dowling geometries~\cite{ky49}. The von Staudt constructions of K\"uhne, Pendavingh and Yashfe~\cite{kpy65} relate multilinear representations to matrix equations. Their Theorem~3.5 and Remark~3.6 discuss the difficulty of the converse for matrices. In our period problem the existence question has the same affirmative answer on every input. In network coding, Das and Rai~\cite{dasrai} realized prescribed divisibility of message dimensions over finite fields. Network solvability imposes different constraints from an entire matroid rank table.

A recent preprint, \emph{Multilinear Characteristic Sets of Matroids}~\cite{hex}, studies which characteristics admit some dimension. Its Theorem~4.1 states a transfer for integer noncommutative polynomial equations preserving the original dimension over infinite fields. It also states a forward defect bound with no loss and with all bases exact. We spell out what would follow from that statement here. The main results below have independent proofs.

For the exact spectrum one could use unital representations of $\prod_i M_{d_i}(\mathbb Z)$, specified by the multiplication table of its matrix units and the sum of the diagonal units equal to the identity. The diagonal idempotents give a direct sum, with equally sized summands within each factor, since the opposite matrix units give inverse maps between them. Thus the possible dimensions are just the positive sums of the $d_i$. Even the unit excess follows conditionally by a different choice of equations. Use mutually orthogonal idempotents $P_{ij}$ summing to $I$, indexed by $j$ modulo $d_i$, and an invertible $X$ with
\[
       XP_{ij}X^{-1}=P_{i,j+1}.
\]
Inverses are encoded by extra variables. Exact solutions have the same dimension set. At arbitrary $m$ choose one cycle, label coordinates $0,\ldots,m-1$ successively by its residues, and take the coordinate projections for these labels, setting unused projections to zero. The cyclic shift on all $m$ coordinates violates each equation in rank at most one, only at the wrap. In the cited transfer, exact bases imply all lower rank bounds because independent subsets extend to bases. This would give \eqref{eq:binary} as well.

\paragraph{A conditional route to the period obstruction.}
There is also a short reduction from the existence problem of~\cite[Theorem~1.3]{kuhneyashfe36}, conditional on the incidence theorem of~\cite{hex}. Fix the same infinite field $K$ throughout this deduction, using the fixed-field assertion of~\cite{kuhneyashfe36}. First encode exact multilinear representation of an input matroid of rank $r$ by a finite matrix system $\mathcal E$. Use $r$ block rows per element and require each basis matrix to have a two-sided block inverse. For each subset, express its columns in the span of a chosen basis of the subset by unknown block coefficients. This handles loops by zero columns. Expanding the block equations gives integer noncommutative equations whose solution sizes are exactly the feasible dimensions.

Use five pairwise orthogonal idempotents $E_1,E_2,P,P',Q$ summing to $I$. Require equal ranks in each pair $(E_1,E_2)$ and $(P,P')$, and $\rk Q\le\rk P$. To encode the last inequality take $U=PUQ$, $V=QVP$ and $VU=Q$. This amounts to a split injection $\operatorname{im}Q\to\operatorname{im}P$. For each of the two equal-rank pairs use fresh matrices of this kind and additionally impose the reverse product equation (here $UV=P$). Impose $\mathcal E$ in the $P$ corner, replacing $I$ by $P$ and imposing $Z=PZP$ on its variables. The new sizes are exactly
\[
 2a+2b+k>0,\qquad a,b,k\ge0,\quad k\le b,\quad
 b=0\ \text{or $\mathcal E$ has a solution of size $b$}.
\]
Indeed these are the dimensions of the five summands and one can split a space into summands of these dimensions, choose the required isomorphisms and injection, and place a solution on the $P$ summand when $b>0$. Thus two is the minimum and an odd size exists precisely if the input has a solution. The cited incidence statement would carry this conclusion to rank three over $K$. The dimension-two solution uses only the first pair of idempotents.

These deductions delimit the overlap with prior work. Our proof does not assume the preprint. It constructs a single exceptional triple, controls the size of the presentation, and proves undecidability even on a family with bounded pathwidth of the incidence graph of points and lines of size at least three.

\section{From marked group presentations to rank three}\label{sec:transfer}
A marked presentation specifies relators $R$ that must have matrix value $I$ and words $w$ for which $w-I$ must be invertible. We first build a complex where these two tests are the filled and unfilled triangles. We then turn edges into subspaces, making the rank of each triangle measure the failure of its equation. Throughout, transport along a path acts on column vectors. For a word $g_1\cdots g_k$ we traverse the letters from $g_k$ to $g_1$, so that the resulting matrix product is in the displayed order.

\subsection{A triangular presentation with distinguished holes}

We use finite abstract simplicial complexes of dimension at most two. We orient edges when traversing a path. A \emph{marked hole} is a cycle of three edges on three distinct vertices without its triangular face.

\begin{lemma}[Three colors and prescribed holes]\label{lem:tri67}
Given a finite presentation of $G$ and words $w_1,\ldots,w_h$, one can construct a connected simplicial complex $C$ of dimension at most two with the following properties.
\begin{enumerate}
\item Its vertices admit a proper coloring by $1,2,3$ and $\pi_1(C)\cong G$.
\item Its only three-vertex cliques without a face are $h$ vertex-disjoint marked holes. Their loops represent the $w_i$ up to conjugation and inversion.
\end{enumerate}
The simplex count is linear in one plus the number of generators and the total length of the relators and marks, counting at least one letter per word.
\end{lemma}
\begin{proof}
Start with a graph formed by a bouquet of three-edge circles, with one circle for each generator, using a separate pair of new vertices on each circle and a common base vertex. For a nonempty word, take the corresponding oriented closed edge path $v_0,v_1,\ldots,v_l=v_0$ in this graph, with $l\ge3$ and $v_i\ne v_{i+1}$. Make a new circle of $l$ distinct vertices $a_0,\ldots,a_{l-1}$ and attach the triangles
\[
 \{a_i,a_{i+1},v_{i+1}\},\qquad
 \{a_i,v_i,v_{i+1}\}\quad(i\bmod l).
\]
These triangles form the triangulated mapping cylinder of the edge path, with the bottom edges identified with those of the original graph. Repetitions of a bottom vertex or edge cause only the stated bottom identifications, because the top vertices are new and distinct and consecutive bottom vertices are distinct. The cylinder deformation retracts to the graph, and its top circle represents the chosen word. For a relator, cap the top circle by coning it to a new vertex. Thus the operation attaches a disc along the prescribed word up to homotopy. This constructs a finite simplicial presentation complex with fundamental group $G$ (ignore empty relators).

For each marked word make a separate cylinder and leave the top uncapped. For an empty mark use $gg^{-1}$, traversing a generator circle in both directions. If there is no generator, add a dummy generator with relation $g=1$ at the outset. Subdivide the entire complex barycentrically. Each new vertex represents a nonempty old simplex and takes color one plus its dimension. Edges correspond to comparable simplices, so every three-clique is a face. A marked top becomes an induced cycle of alternating colors $1,2$ and length $n\ge6$. Indeed the only comparabilities among its vertices and edges are the cycle incidences.

Choose a vertex $A$ of color one on this cycle and a vertex $B$ three steps away of color two. Let $P,Q$ be its two paths from $A$ to $B$. Cone $P$ and $Q$ to fresh vertices $C_1,C_2$ of color three, respectively. Introduce new vertices $U,V$ of colors one and two. Add the five faces
\[
 C_1AV,\quad C_1BU,\quad C_2AV,\quad C_2BU,\quad C_2VU .
\]
All new edges join different colors. The one missing triangle is $C_1UV$. Indeed the neighbors of $C_1$ induce the path $P$ together with $A,V,U,B$ in succession, and similarly for $C_2$ and $Q$. In the first case only $UV$ lacks a face with the cone vertex. Here $A,B$ are nonadjacent since both paths have length at least three. There is no edge $C_1C_2$. With both cone vertices omitted the new edges form the path $A,V,U,B$ and create no triangle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,edge/.style={line width=.55pt,draw=black!74},every node/.style={font=\small}]
\coordinate (A) at (-3.8,0); \coordinate (B) at (3.8,0);
\coordinate (P) at (-2.1,1.8); \coordinate (R) at (2.1,1.8);
\coordinate (Q) at (-2.1,-1.8); \coordinate (S) at (2.1,-1.8);
\coordinate (C) at (0,.99); \coordinate (D) at (0,-.99);
\coordinate (V) at (-1.18,0); \coordinate (U) at (1.18,0);
\fill[black!6] (A)--(P)--(R)--(B)--(S)--(Q)--cycle;
\fill[blue!10] (A)--(C)--(B)--(D)--cycle;
\fill[white] (C)--(V)--(U)--cycle;
\draw[edge] (A)--(P)--(R)--(B)--(S)--(Q)--cycle
(A)--(C)--(B)--(D)--cycle (A)--(V)--(U)--(B)
(P)--(C)--(R) (Q)--(D)--(S) (V)--(D)--(U);
\draw[edge,line width=.95pt] (C)--(U)--(V)--cycle;
\foreach \v in {A,B,P,R,Q,S,C,D,U,V} \fill (\v) circle(1.55pt);
\node[left] at (A) {$A$}; \node[right] at (B) {$B$};
\node[above] at (C) {$C_1$}; \node[below] at (D) {$C_2$};
\node[below left] at (V) {$V$}; \node[below right] at (U) {$U$};
\node[above] at (0,1.8) {$P$}; \node[below] at (0,-1.8) {$Q$};
\node at (0,.31) {\scriptsize hole};
\end{tikzpicture}
\caption{The annulus for a six-edge top. The two fans attach to $P$ and $Q$. The white triangle is left open.}\label{fig:ring}
\end{figure}

To see the topology, fill $C_1UV$ temporarily. The path $A,V,U,B$ coned from both sides fills the quadrilateral $A,C_1,B,C_2$ in Figure~\ref{fig:ring}. Adding the two outer fans gives a disk. Removing the interior of $C_1UV$ leaves an annulus, which retracts to its outer cycle. Each marked word uses fresh vertices. Subdivision multiplies size by at most a constant in dimension two, and the annulus adds $n+9$ edges and $n+5$ faces. This proves the assertions.
\end{proof}

\subsection{From group representations to one full rank table}

\begin{theorem}[Dimension-preserving group-to-matroid realization]\label{thm:group67}
Given $G$ and $w_1,\ldots,w_h$ as in Lemma~\ref{lem:tri67}, one can effectively construct a single simple rank-three matroid $D$, with size linear in the stated presentation length. Write $D=D(G;w_1,\ldots,w_h)$. For every infinite field $K$ and every positive integer $m$,
\begin{equation}\label{eq:group67}
\begin{split}
 m\in\mathcal S_K(D)\quad\Longleftrightarrow\quad
 &\exists\text{ a homomorphism }\rho:G\longrightarrow\mathrm{GL}_m(K)\\[-2pt]
 &\text{with }\rho(w_i)-I_m\text{ invertible for every }i.
\end{split}
\end{equation}
The forward implication holds over finite fields as well. The construction is uniform in $m$, $K$ and the choice of representation.
\end{theorem}
\begin{proof}
\textit{Transports on the graph.} Let $\Gamma$ be the colored edge graph of $C$ in Lemma~\ref{lem:tri67}. Call a graph triangle filled if it is a face of $C$. The matroid below has $3+|E(\Gamma)|$ elements. The size estimate counts elements, independently of the length of a printed rank table.

For each oriented edge $a\to b$ of $\Gamma$ consider a transport $T_{ab}\in\mathrm{GL}_m(K)$ with $T_{ba}=T_{ab}^{-1}$. Call a filled triangle flat when the product of its three successive transports around the triangle is the identity. We use composition in transport order, so that the product for the path $a\to b\to c\to a$ is $T_{ca}T_{bc}T_{ab}$. We call the product around a loop its holonomy. Flatness and invertibility of the holonomy minus the identity are unaffected by a change of starting vertex or reversal of orientation. These conditions are also invariant under independent vertex gauges $T_{ab}\mapsto P_bT_{ab}P_a^{-1}$.

The right side of \eqref{eq:group67} is equivalent to transports flat on filled triangles with invertible holonomy minus identity on each marked hole. Indeed, fix a spanning tree and a basepoint. A representation assigns to each oriented edge the matrix of the loop obtained by adjoining the two tree paths to and from the basepoint. Conversely, products along based loops give a homomorphism because backtracking and replacing two edges of a face by the third preserve the product. These are the edge-path relations for the fundamental group. The holes represent the designated words up to conjugation and inversion.

\smallskip\noindent\textit{Lines and bases.} Construct the matroid on three frame labels $b_1,b_2,b_3$ and one label for each edge of $\Gamma$. Prescribe the following nontrivial lines (rank-two flats of size at least three). For each pair of colors $i,j$, use the side line consisting of $b_i,b_j$ and all edges between those colors, provided its size is at least three. For each filled triangle, use its three edge labels as a line. Any two prescribed lines intersect in at most one label. For the filled-triangle lines this holds because two distinct triangles in a simple graph cannot share two edges. For a side and a triangle it holds because there is one triangle edge of each color pair. Supply a two-element line for every pair not yet covered. Take as bases the triples not contained in any line. Every pair extends to such a triple since its line omits at least one frame point. For basis exchange, if $e\in B\setminus B'$ and every possible replacement from $B'\setminus B$ were on the unique line through $B\setminus\{e\}$, then all of $B'$ would lie on that line, a contradiction. The frame is a basis.

\smallskip\noindent\textit{Necessity.} Suppose this matroid has an exact $m$-representation. The frame subspaces split the total space as $V_1\oplus V_2\oplus V_3$, with each $V_i$ of dimension $m$. Fix identifications $V_i\cong K^m$. An edge label between colors $i,j$ is in $V_i+V_j$ and intersects both coordinate subspaces trivially by the side ranks and pair ranks. Hence, with orientation from $i$ to $j$, its subspace has the unique graph form
\begin{equation}\label{eq:edgegraph67}
 E_{ab}=\{(-x,T_{ab}x):x\in K^m\}\subset V_i\oplus V_j,
\end{equation}
with $T_{ab}$ invertible. Reversing the orientation corresponds to the inverse transport. For any triple of edge labels, one of each color pair, orient them $1\to2\to3\to1$, and write $T_1,T_2,T_3$ for their transports. The kernel of the sum map from the three graph subspaces is identified with $\ker(T_3T_2T_1-I_m)$. The three coordinate equations successively read $x_2=T_1x_1$, $x_3=T_2x_2$, $x_1=T_3x_3$. The first component determines the other two, so the kernel has dimension $m-\rk(T_3T_2T_1-I_m)$. Subtracting this from the domain dimension $3m$ gives the rank of the triple,
\begin{equation}\label{eq:rank67}
              2m+\rk(T_3T_2T_1-I_m).
\end{equation}
In particular a filled graph triangle has identity product, and an unfilled graph triangle has invertible product minus identity, by the matroid's prescribed ranks. The preceding recovery proves necessity, over any field.

\smallskip\noindent\textit{Sufficiency.} Take the transport system from a representation of $G$. The main issue is to get all the other ranks right, even for triples of graph edges that do not meet. Associate an independent scalar variable $s_a$ to every colored vertex of $\Gamma$ and multiply the transport of an oriented edge $a\to b$ by $s_b/s_a$. Initially regard the variables as invertible indeterminates. This operation leaves every actual triangle product unchanged. On a given color pair, distinct edges have distinct Laurent monomials $s_b/s_a$ because their colored endpoints differ. Thus the difference of their new transports is invertible over the rational function field. Its determinant is a nonzero Laurent polynomial by the nonzero leading and constant coefficients of $\det(zA-B)$ for invertible $A,B$ and a nontrivial monomial ratio $z$. The same-side graph subspaces are therefore pairwise complementary in their side space.

For a triple of edge labels, one from each color pair, the product of their scalar monomials in cyclic color order equals one identically if and only if they are the edges of a genuine graph triangle. Indeed in each color the unique incoming and outgoing vertex must cancel separately in the exponent vector. If they do not form a graph triangle, their product is $zT_3T_2T_1$ with nontrivial monomial $z$, so its difference from the identity has nonzero determinant as a Laurent polynomial. If they do form a graph triangle, the product is unchanged and is either identity on filled triangles or has invertible difference from identity on the marked holes. All these nonzero determinant requirements and the nonvanishing of all vertex variables can be met simultaneously over an infinite field, since there are finitely many requirements and their product, after clearing monomial denominators, is a nonzero polynomial.

With these specialized transports, assign the frame coordinate subspaces and the graph subspaces \eqref{eq:edgegraph67}. Every pair has rank $2m$. On a side this was just proved, and on distinct sides or with a frame point off the side it follows from the invertible projections to exclusive coordinates. Three labels on one side have rank $2m$. If a triple contains two labels of a side and a third label outside that side, the first pair spans the entire side and the third projects onto the missing coordinate, giving rank $3m$. Every triple containing a frame label either lies on one side, is the frame itself, or is of the latter spanning type. The only remaining triples contain one edge label of each color pair, and their ranks are precisely those in \eqref{eq:rank67}, as established above. These pair and triple ranks determine all larger subset ranks. A set of rank two is contained in a line, on which any two labels span all the subspaces by the triple ranks, and any other set with at least three labels contains a basis triple. Thus the entire rank table is realized exactly, at the original dimension $m$. This proves sufficiency and \eqref{eq:group67}.
\end{proof}

\subsection{The cost of an inexact relator}
For a word $w$, write $T_w$ for the ordered product obtained by substituting the assigned matrices and their inverses. A rank bound on $T_R-I$ for $R=AB^{-1}$ is equivalently the same bound on $T_A-T_B$, by invertible right multiplication.

\begin{lemma}[One three-point line per relator]\label{lem:transport75}
Use the construction of Theorem~\ref{thm:group67} for a finite presentation with nonempty relators $R_1,\ldots,R_v$ and marked words $w_l$. There are fixed, distinct three-point lines $H_1,\ldots,H_v$ in $D$ with the following property. Assign arbitrary invertible $m$-by-$m$ matrices to the generators over an infinite field $K$. If every $T_{w_l}-I_m$ is invertible, there are subspaces of dimension $m$ in $K^{3m}$ satisfying
\begin{equation}\label{eq:local}
 r_U(X)-m r_D(X)=
 \begin{cases}
 \rk(T_{R_i}-I_m), & X=H_i,\\
 0, & X\notin\{H_1,\ldots,H_v\}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Begin on the bouquet graph in Lemma~\ref{lem:tri67}, assigning invertible transports with the specified generator holonomies. Assign the identity to any dummy generator introduced for an empty marked word. Use identity on two edges of each generator circle and the prescribed matrix on the remaining oriented edge. Reverse orientations use inverses. In each mapping cylinder of a word, identify each new top vertex fiber with the fiber of its corresponding bottom vertex. Copy the transports of the bottom path to the top edges, and assign the diagonal edges by composition through the spokes. Both triangles over each bottom edge are flat. The top cycle therefore has exactly the word holonomy, up to the starting vertex convention.

\smallskip\noindent\textit{Caps and subdivision.}
For a cap with boundary $a_0,\ldots,a_{l-1}$, assign the radial transports from its center by $P_0=I$ and $P_{i+1}=T_{a_i a_{i+1}}P_i$ for $0\le i<l-1$. All cap faces except the last are flat. The last has the boundary product up to conjugation or inversion. Both operations preserve $\rk(T-I)$. Split every old edge into two steps with the old product, consistently on all incident faces. Each triangle becomes a fan from its barycenter. Use the same radial rule in each fan, choosing an initial edge once and for all. Each relator thus has a unique designated small face with its original defect. All other small faces are flat, independently of other relators.

\smallskip\noindent\textit{Marked annuli.}
Use the notation of Figure~\ref{fig:ring}. Let $L_P,L_Q$ be the transports along the two paths from $A$ to $B$. Take $C_i\to A$ to be the identity and extend along each fan using the successive path products, so that $C_1\to B$ and $C_2\to B$ carry $L_P,L_Q$. Assign identities on $A\to V$, $B\to U$ and both $C_i\to V$. Assign $L_P,L_Q$ to $C_1\to U,C_2\to U$ respectively, and $L_Q^{-1}$ to $U\to V$. This makes all five added faces flat. The holonomy on $C_1,U,V,C_1$ is $L_Q^{-1}L_P$, the required boundary product.

\smallskip\noindent\textit{All subset ranks.}
The scalar vertex choices from Theorem~\ref{thm:group67} preserve actual triangle products and ensure the same nonvanishings on all other required determinants. All pairs, side lines and bases have their target ranks. Equation~\eqref{eq:rank67} gives exactly the excess stated in \eqref{eq:local} on the three edge labels $H_i$ of the designated face. Any set of four or more labels either lies on a side or contains a basis. In particular, no proper superset of $H_i$ incurs an excess.
\end{proof}

\begin{lemma}[Concentration on a fixed triple]\label{lem:spread}
Fix a marked presentation of length $n$ and an integer $D_0\ge1$. There is a simple rank-three matroid on $O(n+\log(2D_0))$ elements whose spectrum over each infinite field is the set of dimensions of representations satisfying all the marked invertibility tests. One distinguished three-point line $H$ satisfies \eqref{eq:one} over each such field whose spectrum contains a $d\le D_0$, with $S$ taken to be the spectrum over that field.
\end{lemma}
\begin{proof}
Write $L=\lceil\log_2 D_0\rceil$. Adjoin a generator $b$ and the relator $b=1$. Put $c_0=b$ and introduce new generators $c_{j+1}$ and $y_{j+1}$ with defining relations
\begin{equation}\label{eq:spread}
 c_{j+1}=c_j y_{j+1} c_j y_{j+1}^{-1}\quad (0\le j<L).
\end{equation}
Replace every mark $w$ by $w c_L$. Exact solutions are unchanged on the original variables because $b=1$ forces every $c_j=1$ and the $y_j$ can be chosen freely. The word $c_L$ is now a single generator, so the asserted size follows from Theorem~\ref{thm:group67}. Choose $H$ in Lemma~\ref{lem:transport75} to correspond to the relator $b=1$.

Fix an infinite field with a feasible $d\le D_0$. In the feasible dimensions exact assignments suffice. Suppose now that $m$ is excluded. Write $m=kd+r$ with $0<r<d$, since all positive multiples of $d$ are feasible. Take $k$ exact copies of the given $d$-dimensional solution on the old generators and let those generators act trivially on an extra $r$-space. All new generators act trivially on the exact copies. On the extra space take
\[
 b=\operatorname{diag}(z,1,\ldots,1),\qquad
 z\in K^\times,\quad z^a\ne1\quad(1\le a\le 2^L).
\]
Only finitely many scalars are forbidden. Each $c_j$ on the extra space will be diagonal with entries $z^a$, $0\le a\le 2^j$. If $t$ entries have positive exponents, choose $y_{j+1}$ to permute these positions onto a set meeting the old set as little as possible. Equation~\eqref{eq:spread} adds exponents, so the new number of positive positions is $\min(2t,r)$. Starting from one position, after $L$ steps all $r$ positions have positive exponents.

On each old block $wc_L$ acts as $w$, and on the extra block it acts as $c_L$. Hence every marked difference is invertible. All relations are exact except $b=1$, whose defect is one. Equation~\eqref{eq:local} proves the claim.
\end{proof}

\section{One spectrum over all infinite fields}\label{sec:all}
The construction here uses only shifts and diagonal matrices. Roots of unity need not be present in the field. An invertible marked difference forces at least one family of eigenvalues to have full period on each joint generalized eigenspace.

\begin{lemma}[A test for shorter periods]\label{lem:filter}
Let $d\ge1$ and let $P(d)$ be its set of prime divisors. For $A\subseteq P(d)$ put $h_A=\sum_{q\in A}d/q$ modulo $d$. For nonzero scalars indexed modulo $d$ put
\[
 B_d(t)=\prod_{A\subseteq P(d)}t_{h_A}^{\,(-1)^{|A|}}.
\]
If the cyclic list $t$ has a period properly dividing $d$, then $B_d(t)=1$. Over every infinite field there is a list for which $B_d$ differs from one on every rotation of the list and of its reversal.
\end{lemma}
\begin{proof}
A proper least period $e\mid d$ divides $d/q$ for some prime $q\mid d$. Pairing $A$ without $q$ with $A\cup\{q\}$ cancels the corresponding factors. On the other hand the $h_A$ are distinct. If two subsets differ at $q$, reduce their difference of sums modulo the largest power of $q$ dividing $d$. The contribution $\pm d/q$ survives and every other term vanishes. Thus the displayed monomial and each of its translates and reversals are nonconstant, including $B_1(t)=t_0$. Avoid the finitely many equations that they equal one by the nonzero polynomial argument over an infinite field.
\end{proof}

For example $B_6(t)=t_0t_5/(t_2t_3)$. A list of period two cancels the factors in pairs, as does a list of period three. We require only that $B_d\ne1$ implies full period. Some full-period lists can also give value one.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
Direct sums prove necessity. The trivial group with the identity as a marked word gives the empty spectrum by Theorem~\ref{thm:group67}. Otherwise Lemma~\ref{lem:arith} gives a finite list of generators. Remove duplicates to obtain distinct positive generators $d_1,\ldots,d_s$ of $S$.

\smallskip\noindent\textit{The presentation.}
Use a generator $x_i$ and a cyclic list of generators $u_{i,j}$, $j\in\mathbb Z/d_i\mathbb Z$, for each $i$. Require
\[
 x_i u_{i,j} x_i^{-1}=u_{i,j+1}.
\]
All the $u$'s commute with each other, all the $x$'s commute with each other, and $x_i$ commutes with every $u_{l,j}$ for $l\ne i$. The $x_i$ have no order relation. Use just one marked word
\[
 W=\prod_{i=1}^s B_{d_i}(u_{i,\cdot}),
\]
with factors taken in any fixed order. We first calculate the dimensions of this marked presentation.

The presentation can be written with length $O(\sum_i d_i)$. Within family $i$ impose commutation of $u_{i,0}$ with every $u_{i,j}$. For every ordered pair $i\ne l$ impose commutation of $x_i$ with $x_l$ and with $u_{l,0}$, and of $u_{i,0}$ with $u_{l,0}$. Conjugation by the commuting shifts first gives the cross-family shift relations, then gives the remaining commutations. There are $O(s^2)$ cross-family relations, and $s(s+1)/2\le\sum_i d_i$. The mark uses at most $d_i$ letters from family $i$ by the distinctness in Lemma~\ref{lem:filter}. Use this shorter presentation in the construction.

\smallskip\noindent\textit{Exclusion.}
Suppose the presentation admits matrices of dimension $m$ with $W-I$ invertible. Extend scalars to an algebraic closure and decompose into joint generalized eigenspaces of the commuting $u$'s. This follows by successively taking primary decompositions, each preserved by the remaining operators. On each nonzero space the eigenvalue of $W$ is the product of the tests on the lists of eigenvalues, by simultaneous triangularization. This product differs from one. At least one list, say $i$, therefore has full period $d_i$.

The product $x_1\cdots x_s$ permutes these spaces by rotating each list by one step, sending the eigenvalue at index $j-1$ to index $j$ by the conjugation relation. The orbit length is the least common multiple of the least periods of the lists. In particular it is divisible by $d_i$. All spaces in that orbit have equal dimension, so their total dimension belongs to $S$. Summing over orbits gives $m\in S$. No diagonalizability assumption was used.

\smallskip\noindent\textit{Realization.}
Fix any one generator $d=d_i$. Choose $t$ as in Lemma~\ref{lem:filter}. For $k\in\mathbb Z/d\mathbb Z$ set
\[
 x_i e_k=e_{k+1},\qquad u_{i,j}e_k=t_{k-j}\,e_k .
\]
Every other family acts by identities. The conjugation relations hold on each basis vector. Every diagonal entry of $W$ tests a rotation of the reversed list, so $W-I$ is invertible. Taking direct sums gives all positive sums of the $d_i$.

The single marked presentation just constructed has precisely the desired spectrum. Apply Lemma~\ref{lem:spread} with $D_0=\min_i d_i$. The extra length is absorbed by $O(\sum_i d_i)$. Formula~\eqref{eq:one} and integrality prove \eqref{eq:binary}.
\end{proof}

\section{Exceptional characteristics and smaller constructions}\label{sec:char}
This section works over algebraically closed fields. Two distinct auxiliary primes for each generator let us use a root of unity even when one prime equals the characteristic.

\begin{theorem}[Characteristic-uniform and finitely prescribed spectra]\label{thm:char68}
Let $S_0$ be an additive subset of $\mathbb Z_{>0}$. Let $F$ be any finite set of primes and, for each $p\in F$, let $S_p$ be an additive subset of $S_0$ (possibly empty). There is a single simple rank-three matroid $M$ such that, over every algebraically closed field $K$,
\begin{equation}\label{eq:menu68}
 \mathcal S_K(M)=
 \begin{cases}
 S_p,&\operatorname{char}K=p\in F,\\
 S_0,&\operatorname{char}K\notin F.
 \end{cases}
\end{equation}
Whenever the prescribed set in the given characteristic is nonempty, \eqref{eq:one} holds with the prescribed set and the same distinguished line $H$ for all such characteristics. The construction is effective from finite generating lists. For $F=\varnothing$ and $S_0=d\N$ it uses $O(\log(2d))$ elements.
\end{theorem}
\begin{proof}
If $S_0$ is empty, all the prescribed sets are empty and Theorem~\ref{thm:all} applies. Otherwise choose a finite list $d_1,\ldots,d_s$ generating $S_0$, enlarging the list to contain a set of generators for every $S_p$. All the additional generators belong to $S_0$, so this does not change the generated semigroup. Let $J_p\subseteq\{1,\ldots,s\}$ be a set of indices generating $S_p$, empty if $S_p$ is empty. 

For each $i$ choose two primes $\ell_{i,1},\ell_{i,2}$ congruent to one modulo $d_i$. Require all the primes to be pairwise distinct and outside $F$. One can find them by searching for successive primes congruent to one modulo $2d_i$ times the product of all forbidden and previously used primes, using Linnik's theorem~\cite{xylouris68}. Choose $1\le a_{i,b}<\ell_{i,b}$ of multiplicative order $d_i$ modulo $\ell_{i,b}$, possible by cyclicity of the multiplicative group of a finite field.

Use a presentation with generators $x$, $u_{i,b}$ and $v_p$ ($p\in F$), and relations
\begin{equation}\label{eq:action68}
 \begin{gathered}
 u_{i,b}^{\ell_{i,b}}=1,\qquad v_p^p=1,\\
 x u_{i,b}x^{-1}=u_{i,b}^{a_{i,b}},\qquad x v_p x^{-1}=v_p,
 \end{gathered}
\end{equation}
with every pair of generators among the $u$'s and $v$'s commuting. This is a presentation of a semidirect product of an abelian product of cyclic groups by the infinite cyclic group generated by $x$. Prescribe the marked words
\begin{equation}\label{eq:marks68}
 w_0=\prod_{i=1}^s\prod_{b=1}^2 u_{i,b},\qquad
 w_p=v_p\prod_{i\in J_p}\prod_{b=1}^2 u_{i,b}\quad(p\in F).
\end{equation}
We compute exactly the dimensions of group representations for which every marked word has invertible difference from the identity.

Fix such a representation in dimension $m$ over an algebraically closed field $K$. Decompose $K^m$ into simultaneous generalized eigenspaces of the commuting $u$'s and $v$'s. This is possible by successive primary decompositions for the commuting operators. No semisimplicity of the group is assumed. On a joint generalized eigenspace denote the eigenvalues of the $u$'s by $\lambda_{i,b}$ and those of the $v$'s by $\xi_p$. The eigenvalue of each marked word is the corresponding product. For example, one may simultaneously triangularize the commuting operators on this space. Their diagonal entries are the indicated eigenvalues. All the eigenvalues in the $u$ and $v$ lists have orders dividing their respective primes. Those whose prime is the characteristic equal one, even if the operator has a nontrivial unipotent part.

Call $(i,b)$ active when $\lambda_{i,b}\ne1$. On every nonzero joint generalized eigenspace, invertibility for $w_0$ forces at least one active pair. If $\operatorname{char}K=p\in F$, then $\xi_p=1$ and invertibility for $w_p$ forces at least one active pair with $i\in J_p$. In particular no representation is possible in that characteristic if $J_p$ is empty. Since $\ell_{i,b}$ is prime, each active eigenvalue has exact order $\ell_{i,b}$.

The operator $x$ permutes the joint generalized eigenspaces by the action of the exponents $a_{i,b}^{-1}$ on the $\lambda_{i,b}$, with the $\xi_p$ unchanged. Indeed, the conjugation relations give this action on eigenvalues and transport the generalized eigenspaces isomorphically. For an active pair, the smallest positive power of the action that restores its eigenvalue is $d_i$. For an inactive pair it is one. Consequently the length of an orbit of joint eigencharacters is exactly
\begin{equation}\label{eq:orbit68}
        L=\operatorname{lcm}\{d_i:(i,b)\text{ active for some }b\}.
\end{equation}
Every space in the orbit has the same dimension $h>0$, and its orbit contributes $Lh$ to $m$. In characteristic outside $F$, at least one $d_i$ divides $L$, so $Lh\in S_0$. In characteristic $p\in F$, at least one $d_i$ with $i\in J_p$ divides $L$, so $Lh\in S_p$. Adding the orbit dimensions proves the necessary inclusions in \eqref{eq:menu68}. This argument is valid even when the characteristic divides an orbit length.

Conversely, fix any generator index $i$ permitted in the characteristic. All indices are permitted outside $F$, and those of $J_p$ are permitted in characteristic $p\in F$. Choose $b$ with $\ell=\ell_{i,b}\ne\operatorname{char}K$. One of the two auxiliary primes always works. Write $a=a_{i,b}$ and choose a primitive $\ell$th root $\zeta\in K$. Exponents $a^{-j}$ are read modulo $\ell$. On a basis $e_j$ ($j\in\mathbb Z/d_i\mathbb Z$), define
\begin{equation}\label{eq:cyclic68}
 x e_j=e_{j+1},\qquad u_{i,b}e_j=\zeta^{a^{-j}}e_j.
\end{equation}
Set all other $u$'s to the identity. For each $p\in F$ different from the characteristic, set $v_p$ to any primitive $p$th root of unity times the identity. Set the $v_p$ of the characteristic, if present, to the identity. All relations \eqref{eq:action68} hold. The eigenvalues of $w_0$ are nontrivial $\ell$th roots. For $p\ne\operatorname{char}K$, the $p$th-root factor in $w_p$ cannot cancel a factor of order $\ell$ (the two primes differ), and for $p=\operatorname{char}K\in F$ the allowed index $i\in J_p$ supplies the nontrivial $\ell$th-root factor. Thus every marked difference is invertible. Direct sums of these representations realize all positive sums of the permitted generators, in exactly those dimensions. This computes the exact spectrum of the marked presentation. Let $D_0$ be the largest of the minima of the finitely many nonempty prescribed sets. Apply Lemma~\ref{lem:spread} once with this $D_0$. It preserves all exact spectra, including empty ones, and works at the same line in all nonempty cases.

\smallskip\noindent\textit{Size for a single generator.}
For $d\ge2$, Linnik's theorem gives the following bound. There are absolute constants $C,L_0$ such that the least prime congruent to one modulo an integer $h\ge2$ is at most $Ch^{L_0}$. Choose $\ell_1\equiv1\pmod d$ within this bound and $\ell_2\equiv1\pmod{d\ell_1}$ within the bound for that modulus. They are distinct and $\log\ell_i=O(\log d)$. Their corresponding action exponents have binary length $O(\log d)$. For a power $u^n$ introduce variables $b_0=u$, $b_{j+1}=b_j^2$ up to the last binary digit of $n$ and replace $u^n$ by the product of the selected $b_j$. The definitions force exactly the intended powers. The compressed presentation has length $O(\log d)$ and the same tests. The extra length from Lemma~\ref{lem:spread} with $D_0=d$ is $O(\log d)$ as well. For $d=1$ fixed primes suffice.
\end{proof}

\begin{example}
Take $S_0=\langle2,3\rangle_{>0}$, $S_2=2\N$ and $S_3=3\N$. The same matroid has optimum one exactly at odd dimensions in characteristic two, at nonmultiples of three in characteristic three and at dimension one alone in every other characteristic. The hypothesis $S_p\subseteq S_0$ is sufficient for this construction. It is not necessary for general matroids, since the Fano matroid has a scalar representation precisely in characteristic two.
\end{example}
\begin{corollary}[Uniform exponential arithmetic delays]\label{cor:delay68}
There is a family of simple rank-three matroids on $O(k)$ elements whose spectrum over every algebraically closed field is $\langle2^k,3^k\rangle_{>0}$ ($k\ge1$). The least feasible dimension is $2^k$, the eventual period is one and the conductor is $(2^k-1)(3^k-1)$, in every characteristic.
\end{corollary}
\begin{proof}
Use the proof of Theorem~\ref{thm:char68} with two generators, $F=\varnothing$ and $D=6^k$. Choose the four auxiliary primes successively congruent to one modulo $D$ times the product of the previously chosen primes. Four applications of Linnik's theorem give logarithms $O(k)$ for all four primes. The action exponents and the exponents in all power relations have binary length $O(k)$. The number of generators before binary compression, relations between different generators and marked words is bounded independently of $k$. Lemma~\ref{lem:spread} with $D_0=2^k$ adds $O(k)$ letters. Thus the ground size is $O(k)$. For $a=2^k$ and $b=3^k$, the least nonnegative sums in the residues modulo $a$ are $jb$ for $0\le j<a$, by coprimality. The largest missing positive integer is thus $(a-1)b-a$. Adding one gives the asserted conductor.
\end{proof}

\begin{remark}[Overlap for prescribed characteristics]
The exact part of Theorem~\ref{thm:char68} also has a conditional derivation from the incidence statement of~\cite{hex}. Put $N=\prod_{p\in F}p$. In the matrix-unit argument of Section~\ref{sec:prior}, use one $M_d(\mathbb Z[1/N])$ for every generic generator and one $M_d(\F_p)$ for every generator prescribed at $p$. On the identity idempotent $e$ of a generic factor impose $Ny=e$ with $y=eye$. For a factor at $p$ impose $pe=0$. These finite equations force disallowed factors to vanish and leave the allowed matrix units available. This observation also permits changes beyond inclusions. We use the cyclic construction for the explicit size estimates and the direct rank calculation.
\end{remark}

\section{Undecidability with a dimension-two witness}\label{sec:decision}
We make the existence of an odd dimension equivalent to the survival of a group element in a finite quotient. We then vary the construction to prescribe any admissible nonempty finite initial segment of the spectrum. The approximation promise of~\cite[Theorem~14.3]{hex} concerns existence of an exact representation. Here every input already has an exact witness.

We use two classical external group-theoretic facts. The uniform word problem for finite groups is undecidable (Slobodskoi~\cite{slobodskoi68}, in the form of \cite[Theorem~1.4]{kuhneyashfe36}). Given a finite presentation of a group $G$ and a word $w$, one cannot decide whether there is a homomorphism from $G$ into some finite group with $w$ nonidentity. We also use Mal'cev's residual finiteness theorem for finitely generated linear groups over a field \cite{malcev68}. Thus if a word is nonidentity in a finite-dimensional representation of $G$ over any field, it survives in a finite quotient of $G$. We also use the fixed-presentation version of the first result. By Bridson and Wilton~\cite[Theorem~2.1]{bw} one can fix a finitely presented $G$ for which survival in a finite quotient is undecidable as a function of $w$ alone.

\begin{lemma}[Removing fixed eigenvalues]\label{lem:comm68}
Given a finitely presented group $G$ and word $w$, adjoin three free generators $y,z_1,z_2$ and write
\begin{equation}\label{eq:comm68}
                  c=[w,z_1][ywy^{-1},z_2],
           \qquad [u,v]=uvu^{-1}v^{-1}.
\end{equation}
If $w$ is the identity in every finite quotient of $G$, then $c$ is the identity in every finite-dimensional linear representation over any field. If $w$ survives in a finite quotient $Q$, then over any infinite field and at each dimension $m\ge |Q|$ there is a representation with $c-I$ invertible.
\end{lemma}
\begin{proof}
The first assertion follows by applying Mal'cev's theorem to the image of $G$. For the second write $m=k|Q|+r$ with $k\ge1$ and $0\le r<|Q|$. Use $k$ copies of the left regular action of $Q$ and $r$ trivial coordinates. The matrix $P$ representing $w$ permutes the basis, moving all $k|Q|$ regular indices. Swap the $r$ fixed indices with $r$ distinct moved indices by a permutation matrix $Y$. Thus $P$ and $YPY^{-1}$ have no common fixed index. Give $y$ the matrix $Y$.

Let $z_1,z_2$ act by diagonal matrices with independently variable nonzero diagonal entries $a_i,b_i$. If $\pi,\sigma$ are the permutations of $P,YPY^{-1}$, respectively, the commutators in \eqref{eq:comm68} are diagonal, and their product has $i$th entry
\begin{equation}\label{eq:diag68}
                  \frac{a_{\pi^{-1}(i)}}{a_i}\,
                  \frac{b_{\sigma^{-1}(i)}}{b_i}.
\end{equation}
This Laurent monomial is nonconstant for every $i$, since at least one of $\pi,\sigma$ moves $i$ and the two variable lists are disjoint. The product of the finitely many differences of these monomials from one is nonzero as a Laurent polynomial over any field. After clearing denominators and including the variables themselves among the required nonzero factors, it admits a nonvanishing specialization over every infinite field. This makes $c-I$ invertible in the given dimension. The three extra generators are free, so these choices impose no additional relations on $G$.
\end{proof}

\Needspace{14\baselineskip}
\begin{theorem}[Dichotomy for the promised inputs]\label{thm:promise68}
From a finite presentation of a group $G$ and a word $w$ one can effectively construct a simple rank-three matroid $M(G,w)$. Over every infinite field $K$ its least exact dimension is two. More precisely, the following alternatives hold.
\begin{enumerate}
\item If $w$ is killed by every finite quotient of $G$, then $\mathcal S_K(M(G,w))=2\mathbb Z_{>0}$.
\item If $w$ survives in some finite quotient of $G$, then $\mathcal S_K(M(G,w))=\langle2,h_K\rangle_{>0}$ for an odd integer $h_K\ge3$. In particular its gcd is one. If a finite quotient $Q$ separates $w$, then $h_K\le |Q|+1$ for every infinite $K$.
\end{enumerate}
The alternatives are uniform over all infinite fields. We do not assert field independence of $h_K$. Thus the period and a finite generating list cannot be computed on the promised family.
\end{theorem}
\begin{proof}
Take the presentation of Lemma~\ref{lem:comm68} and form its free product with the group on two generators $a,x$ with relations
\[
                     xax^{-1}=a^{-1},\qquad x^2=1.
\]
Use only one marked word, namely $a^2c$. Apply the effective single-matroid construction of Theorem~\ref{thm:group67}. Its ground size is at most a constant times the total length of the input presentation and word plus one. None of the finite quotient sizes enter the construction.

Every one-dimensional representation sends commutators to the identity and sends $a$ to a scalar satisfying $a=a^{-1}$, so $a^2c=1$. Thus there is no exact scalar representation in any field. On the other hand there is an exact group representation in dimension two over every infinite field. Represent $G$ and $y,z_1,z_2$ trivially, take $a=\operatorname{diag}(\lambda,\lambda^{-1})$ with $\lambda\in K^\times$ and $\lambda^2\ne1$, and let $x$ exchange the two basis vectors. The marked word has invertible difference from identity. Repeating this representation proves feasibility in every even dimension. These facts establish the promised minimum independently of the group input. Moreover the construction of the two-dimensional witness from a group presentation is effective over any computable infinite field (choose a suitable $\lambda$ and the nonzero generic parameters in Theorem~\ref{thm:group67}).

\smallskip\noindent\textit{Even dimensions only.} Suppose first that every finite quotient kills $w$. In every finite-dimensional representation we then have $c=I$ by Lemma~\ref{lem:comm68}. Hence the marked-word condition is that $a^2-I$ is invertible. Over an algebraic closure of the representation field, all eigenvalues $\lambda$ of $a$ are nonzero with $\lambda^2\ne1$. The relation $xax^{-1}=a^{-1}$ pairs the generalized eigenspaces for $\lambda$ and $\lambda^{-1}$ isomorphically. These two eigenvalues are distinct in all characteristics. The dimensions therefore sum to an even integer. This excludes every odd dimension by the necessity in Theorem~\ref{thm:group67}.

\smallskip\noindent\textit{A cofinite spectrum.} Suppose instead that some finite quotient $Q$ separates $w$. Set $a=x=I$, so the marked condition is just invertibility for $c-I$. Lemma~\ref{lem:comm68} provides representations in consecutive dimensions $|Q|,|Q|+1$, one of which is odd. Theorem~\ref{thm:group67} gives exact matroid representations in those dimensions over the original field. Since all even dimensions are feasible, if $h_K$ denotes the least feasible odd dimension, direct sums realize every odd integer at least $h_K$. No smaller odd integer is feasible by definition. Together with the even dimensions this is exactly the stated two-generated spectrum. Here $h_K\ge3$ by the exclusion of dimension one.

\smallskip\noindent\textit{A scalar witness after relaxation.}
At dimension one take all generators trivial except $a=\lambda$ with $\lambda^2\ne1$ and $\lambda\ne0$. The mark succeeds. The only failed relator is $xax^{-1}a=1$, with defect one. By Lemma~\ref{lem:transport75} the resulting assignment is a scalar representation of the relaxation of its designated triple. Adding the dimension-two blocks gives \eqref{eq:one} at every excluded odd dimension with this same triple.

Over a computable infinite field the finitely many scalar choices can be found by exhaustive search, since the required nonvanishings are decidable and simultaneous success is guaranteed. The group-to-matroid map is independent of the chosen field and the two gcd cases are equivalent to the two answers to the uniform finite-group word problem. Thus an algorithm deciding the period on the promised matroids, even when both this scalar witness and a dimension-two witness are supplied over a fixed computable infinite field, would solve the undecidable input problem. A finite generating list would in particular give the gcd. This proves the computational assertions.
\end{proof}

\subsection{What can be computed at a fixed dimension?}\label{sec:effective}
For fixed $m$, exact feasibility over an algebraically closed field is decidable from the characteristic and the input rank table. Use a $3m\times m$ matrix of variables for each label. For each concatenation with desired rank $b$, set its $(b+1)$-minors to zero and require some $b$-minor to be nonzero. The latter condition is encoded by setting a linear combination of those minors, with new variable coefficients, equal to one. The empty minor is one. By the weak Nullstellensatz, feasibility means the resulting ideal over the prime field is proper, decidable by a Gr\"obner basis. Feasibility over any field implies feasibility over the algebraic closure of its prime field, by the same ideal test.

\begin{corollary}[No computable bound on the first odd dimension]\label{cor:nononset68}
Fix any infinite field $K$. Among simple rank-three matroids with minimum feasible dimension two and cofinite spectrum over $K$, neither the first feasible odd dimension $h_K$ nor the conductor is bounded above by a total computable function of the number of elements.
\end{corollary}
\begin{proof}
The last gap in $\langle2,h_K\rangle_{>0}$ is $h_K-2$, so the conductor is $h_K-1$. Either bound would give a computable bound on $h_K$ for the cofinite case. Apply the reduction of Theorem~\ref{thm:promise68} and test every odd dimension up to that bound over the algebraic closure of the prime field of $K$. If the word survives, a witness over $K$ within the bound implies a positive test. If the word is killed by all finite quotients, no odd dimension works over \emph{any} infinite field, including the testing field. This would decide the uniform word problem. The argument needs only the fixed characteristic, with no algorithm for arithmetic in $K$.
\end{proof}
This completes the proof of Theorem~\ref{thm:decision}. A uniform bound is a stronger demand than termination of a search on inputs already known to have period one.

\subsection{A prescribed initial segment}\label{sec:prefix}
The preceding question fixes the spectrum through dimension two. More generally, fix $B\ge1$ and a nonempty $P\subseteq\{1,\ldots,B\}$ closed under additions whose sum is at most $B$. We say a spectrum $S$ has prefix $P$ through $B$ if $S\cap\{1,\ldots,B\}=P$. A list of distinct integers is a \emph{divisibility antichain} if no entry divides another.

\begin{theorem}[Decision criterion for candidate periods]\label{thm:prefix}
The possible periods for prefix $P$ through $B$ are exactly the positive divisors of $\gcd P$. Fix a nonempty finite set $\mathcal D$ of such divisors. The input is a simple rank-three matroid with this prefix and period in $\mathcal D$.
\begin{enumerate}
\item If $\mathcal D$ contains two distinct comparable divisors, computing the period is undecidable over every fixed infinite field. The result still holds with a specified triple as in \eqref{eq:one}, using the actual spectrum for $S$.
\item If $\mathcal D$ is a divisibility antichain, the period can be computed over every fixed computable infinite field and over every fixed algebraically closed field.
\end{enumerate}
\end{theorem}
\begin{proof}
The least eventual period divides every feasible dimension by Lemma~\ref{lem:arith}. Conversely, for a divisor $j$ of $\gcd P$, put
\[
 S_j=P\cup\{m>B:j\mid m\}.
\]
The prefix condition ensures closure under addition and the tail gives gcd $j$. This set has an effective generating list. If $a=\min P$, use $P$ and the members in $(B,B+a]$, since larger members can be reduced by $a$ while staying above $B$. Theorem~\ref{thm:all} realizes $S_j$.

Suppose $h\mid g$ with $h<g$ in $\mathcal D$. Then $S_g\subseteq S_h$. Take the two single-mark presentations of Section~\ref{sec:all} for $S_g,S_h$ before applying Lemma~\ref{lem:spread}, with words $W_g,W_h$. Take their free product with the extension of $G$ from Lemma~\ref{lem:comm68}, using disjoint generator names. Use the two marks
\[
                              W_g c,\qquad W_h.
\]
There are no cross-relations. In dimension $m\in S_g$ choose solutions to both original presentations on the same $m$-space and represent the third factor trivially. Conversely the second mark requires $m\in S_h$. Thus the new spectrum is between $S_g$ and $S_h$ and has the required prefix.

If all finite quotients kill $w$, the first mark forces membership in $S_g$, so the period is $g$. If $w$ survives in $Q$, every $m\in S_h$ with $m\ge |Q|$ works. Indeed take the first factor trivial, realize the second, and make $c-I$ invertible by Lemma~\ref{lem:comm68}. In this case the period is $h$. Apply Lemma~\ref{lem:spread} with $D_0=\min P$ to obtain the stated matroid and distinguished triple. The two answers would decide the finite-quotient question.

Finally, in the antichain case enumerate feasible dimensions. For a computable infinite field dovetail the searches over finite matrix tuples in all dimensions, testing all ranks. For an algebraically closed field use the fixed-dimension tests of Section~\ref{sec:effective}. Eliminate a candidate when it fails to divide a feasible dimension. The true period survives. Any other candidate fails to divide the true gcd, so it must fail on some feasible dimension. The list is finite and the search stops with exactly one entry.
\end{proof}

For example, fixing the even dimensions through any cutoff $B\ge2$ and excluding every odd dimension through $B$ still leaves the undecidable pair $1,2$. In contrast, with minimum six and only $2,3$ as candidates, one feasible dimension not divisible by six decides between them.

\begin{corollary}[Bounded incidence pathwidth]\label{cor:path}
The negative results in Theorems~\ref{thm:decision} and~\ref{thm:prefix} persist on families for which the bipartite incidence graph of elements and lines of size at least three has bounded pathwidth. The bound may depend on the fixed prefix and candidate periods.
\end{corollary}
\begin{proof}
For the reductions in Theorem~\ref{thm:promise68} and Theorem~\ref{thm:prefix}, use the fixed group of~\cite[Theorem~2.1]{bw}. Only one marked word varies. In the prefix construction the two original presentations and the length parameter in Lemma~\ref{lem:spread} are fixed. We construct a sequence of vertex sets (bags) of uniformly bounded size covering the graph, with each edge in some bag and with the bags containing any one vertex forming an interval. This is a path decomposition, of width the largest bag size minus one.

Before subdivision in Lemma~\ref{lem:tri67}, put the entire fixed part of the complex and the first top vertex of the variable cylinder in every bag. Sweep the top circle in order, adding the endpoints of one successive edge per bag. Each cylinder triangle lies in a bag because its bottom vertices are in the fixed bouquet. Vertex intervals are immediate, including at the last edge. Replace each bag by the barycenters of all simplices supported on that bag. Membership of a barycenter is an intersection of vertex intervals, and every chain lies in a bag containing its largest face. The bag sizes stay bounded. Put all new annulus vertices in every bag. Each added face has at most two old vertices, adjacent if two, so it too lies in a bag.

For the incidence graph put the three frame elements and the three side-line nodes in every bag. Insert each edge label in the bags containing its endpoints, and the node of each filled triangle in the bags containing its three vertices. These intervals are nonempty and each triangle node meets all its edge labels within a bag. The resulting sizes are bounded by a function of the previous bound. This proves the claim for the stated incidence graph. Two-point lines are omitted.
\end{proof}

\subsection{Computing a spectrum when the period is supplied}
\begin{proposition}[Stabilization on the characteristic-zero lattice]\label{prop:lattice}
Let $S_0=\Spec_{\mathbb C}(M)$ be nonempty and $g=\gcd S_0$. Write $S_p=\Spec_{\overline{\F}_p}(M)$. Outside an effectively computable finite set of primes, given $M$ and the correct $g$,
\[
 S_p\cap g\N=S_0,\qquad \gcd S_p\mid g.
\]
One can also compute a finite generating list for $S_0$. In particular, if $g=1$, the full spectrum agrees with $S_0$ at every sufficiently large prime.
\end{proposition}
\begin{proof}
Test dimensions in order over characteristic zero until the gcd of the feasible dimensions found equals $g$. This stops by Lemma~\ref{lem:arith}. After division by $g$ the positive sums of those dimensions contain every sufficiently large integer, with a computable threshold obtained by finding one positive sum in every residue modulo the least reduced generator. If $T$ is this threshold on the reduced scale, test all remaining multiples of $g$ below $gT$. The positive tests generate $S_0$, and only finitely many negative tests on $g\N$ need to be retained.

For each of these finitely many tests, compute a Gr\"obner basis over $\mathbb Q$ for the integral system of minors, retaining the arithmetic of the computation. Outside primes dividing the numerators or denominators of any nonzero rational coefficients encountered, the identical computation, including all leading terms and zero tests, is valid modulo $p$. Properness therefore agrees. The feasible generators then belong to $S_p$ and none of the gaps on $g\N$ can be filled. This gives the equality and the divisibility.
\end{proof}

\paragraph{Finite checks.}
The accompanying Python file checks the annuli, transport products and propagation of a single defect. On a separate $12$-element example it checks all $4{,}096$ subset ranks at dimensions two and three, both with flat faces and with one rank-one error. It also tests \eqref{eq:spread}, the arithmetic of the prefix construction and finite instances of the permutation argument. No computational experiment is used to infer undecidability.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}